\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}

\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\NS}{\operatorname{NS}}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\disc}{\operatorname{disc}}

\newcommand{\idn}{\mathbf 1}

\title{Mixed Tate classes of codimension twenty\\on products of K3 surfaces in characteristic three}
\author{Christopher D. Long}
\date{1 January 2027}
\hypersetup{pdftitle={Mixed Tate classes of codimension twenty on products of K3 surfaces in characteristic three},pdfauthor={Christopher D. Long}}
\begin{document}
\maketitle
\begin{abstract}
We give three elliptic K3 surfaces over $\F_3$ of heights two, three and five. On each surface separately all geometric Tate tensors are generated by pairings. For any two of the surfaces the first additional classes on mixed powers require ten copies of each. They are fixed over $\F_3$, with excess dimension $2(10!)^2$. We construct a second pencil on a covering surface whose generic Jacobian or Prym is supersingular. This gives rational Chow motives of abelian type and reduces the algebraicity of all the mixed classes to the higher Tate theorem for abelian varieties. The comparison applies in nine-dimensional families of Weierstrass constant terms for each fixed nonzero nonordinary Hasse quartic and each octic coefficient. We determine the dimension of the factorization locus for every such pair of coefficients. Other examples include a primitive relation on the tenth power of a single surface and cubic relations without an imaginary quadratic Frobenius subfield.
\end{abstract}

\section{Three surfaces over the prime field}\label{intro}

Consider the smooth projective elliptic surfaces $X_h$ over $\F_3$ with equations
\begin{equation}\label{three}
\begin{aligned}
 y^2&=x^3+x^2+B_h(t),\\
 B_2&=t^{12}+t^{11}+t^9+t^8+t^4+t^2+2t,\\
 B_3&=2t^{12}+t^{11}+t^6+t^4+t^3+2t^2+t+1,\\
 B_5&=2t^{12}+t^{11}+2t^9+2t^6+t^4+t+2 .
\end{aligned}
\end{equation}
We use geometric \'etale cohomology over $\Q_\ell$ with $\ell\ne3$, geometric Frobenius, and rational cycle classes, allowing extension of the coefficient field. For a K3 surface $X$ over a finite field of characteristic three put
\[
                V_X=\NS(X_{\overline{\F}_3})^\perp
                     \subset H^2(X_{\overline{\F}_3},\Q_\ell(1)).
\]
This means orthogonality to the image of geometric divisors. A geometric Tate class is fixed by some positive power of Frobenius. A \emph{pairing} in the transcendental part is a Tate tensor on two slots. In the full cohomology we also allow divisors, points and units. By excess we mean the quotient of the geometric Tate space by the span of products of these classes, including all permutations.

\begin{theorem}\label{main}
Each $X_h$ in \eqref{three} is K3 of height $h$, with geometric Picard lattice the hyperbolic plane and geometric automorphism group generated by fibre inversion. All geometric Tate classes on its self-powers are generated by the indicated elementary classes. For $h\ne j$ the following assertions hold.
\begin{enumerate}
\item On $X_h^a\times X_j^b$ there is no excess if $a<10$ or $b<10$.
\item On $X_h^{10}\times X_j^{10}$ the excess is in codimension twenty, is fixed over $\F_3$ and has dimension
\[
                      2(10!)^2=26\,336\,378\,880\,000 .
\]
Its separately symmetric part has dimension two.
\item All the excess classes are algebraic, as are the geometric Tate classes on arbitrary mixed powers of all three surfaces, using the higher abelian Tate input specified below.
\end{enumerate}
\end{theorem}

The first two assertions and the self-power result use no higher abelian Tate theorem. Even the pair of odd heights three and five realizes the stated first occurrence. Contractions cannot generate the new tensors from those on shorter products in these two varieties. The restriction to a given list of factors matters here. Our construction of the classes uses other varieties.

The reason for the dependence is a common, nontorsion norm. With an orientation of the ten inverse pairs of Frobenius labels in each row, their product is
\begin{equation}\label{beta}
             \beta=\frac{-5+\sqrt{-11}}6
              =\frac13\left(\frac{1+\sqrt{-11}}2\right)^2 .
\end{equation}
In particular the common product itself gives no nontrivial relation on an individual row. Sections~\ref{counts} and~\ref{lattice} verify the exact lattice and treat two more surfaces whose first excesses occur on their own powers in exponents ten and three.

\subsection{Geometric result and dependencies}

Over an algebraically closed field $k$ of characteristic three consider a K3 surface with genus-one pencil and elliptic Jacobian
\begin{equation}\label{model}
             y^2=x^3+C(t)x^2+A(t)x+B(t),\qquad
             \deg(C,A,B)\le(4,8,12)
\end{equation}
in a minimal Weierstrass model over $\PP^1$. We regard the coefficients as binary forms of the indicated degrees. Write $E$ for the supersingular elliptic curve $v^2=u^3-u$ and $t_2(X)$ for the transcendental rational Chow motive. Twist $(1)$ lowers cohomological degree by two. Say that $X$ has the comparison if $h(X)$ is of abelian type and
\begin{equation}\label{compare}
        t_2(X)\otimes h^1(E)(1)\simeq h^1(J_X),
            \qquad \dim J_X=22-\rho(X)
\end{equation}
for some abelian variety $J_X$, possibly zero. Abelian type means a retract of a finite sum of Tate twists of motives of abelian varieties.

\begin{theorem}\label{family}
The comparison holds if $C=0$, if $C=1$ and $A=0$, or if the factorization conditions of Theorem~\ref{factor} hold. Moreover for every fixed nonzero $C$ with zero coefficient of $t^2$ and every fixed $A$, a constructible family of dimension at least nine in the thirteen-dimensional space of $B$ gives minimal K3 models of nonconstant $j$ satisfying the comparison.
\end{theorem}

The condition on $C$ is exactly nonordinarity. The dimension in Theorem~\ref{family} is a coefficient-space dimension before taking isomorphisms. We do not claim that all nonordinary models pass the test.

\begin{theorem}\label{mixed}
For a finite list of surfaces as in Theorem~\ref{family} over finite fields the rational Tate conjecture holds in codimension two on every pair after any common finite extension, without a higher abelian Tate theorem. Using the higher abelian input it holds in all codimensions on all mixed powers, including with arbitrary abelian factors. The lattice of relations detected by cycles with nonzero opposite pairing equals the full geometric relation lattice.
\end{theorem}

Our higher abelian input is Milne \cite[Theorem~3.1]{milne}, using the CM Hodge theorem of OpenAI \cite[Theorem~1.1]{oai}. See also van Hoften and Sempliner \cite[Theorem~I and \S1.3]{hs} for a second treatment and its relation to that proof. We separate its use from the geometry in \eqref{compare}, from the arithmetic of the examples and from the pair result. The Tate theorem for the self-square of a K3 in every height is due to Ito, Ito and Koshikawa \cite[Theorem~1.5]{iik}. Li \cite[Theorem~11.4]{li} classifies the possible lattices of Frobenius relations on one K3. His Example~12.10 realizes an integral generator of length ten in characteristic thirteen after extension. We give equations in characteristic three and compute the lattices directly.

For mixed products Pineda Montoya \cite[Theorems~3.2 and~3.10]{spm} gives intersection tests using abelian auxiliaries and the quotient by internal relations. The independence criterion in Lemma~3.6 there assumes that the Galois action contains all individual inversions. In our three examples only simultaneous inversion occurs in the kernel of the action on pairs. The common product in \eqref{beta} survives, even though no individual row has a relation. For the index formalism see Baker \cite[Theorem~4.67]{baker} on a single surface and \cite[Proposition~19]{long} on mixed products. We require no period comparison hypothesis.

The construction first passes to a cover on which the elliptic equation becomes a difference of two squares in characteristic three. Factoring the remaining term gives a new pencil. A supersingularity result for degree-five Artin--Schreier polynomials, already in Katz \cite[Lemma~3.8.4(2)]{katz} using work of van der Geer and van der Vlugt \cite[\S13, in particular Theorem~13.7]{gv}, suffices for \eqref{three}. For the other shapes of $C$ we use a quadratic twist. Four branch points can still be treated by two elementary quadratic sums and an estimate for Laurent polynomials.

\section{An abelian comparison from a second pencil}\label{fibre}

We recall two facts used in the proof. For smooth projective surfaces, transcendental motives and their maps are described by Kahn, Murre and Pedrini \cite[Propositions~7.2.1, 7.2.3 and Theorem~7.4.3]{kmp}. For a pair of surfaces pass from correspondences of codimension two to maps between $t_2$ by taking the transcendental projectors at the two ends. This amounts to quotienting by correspondences with proper support in at least one projection. The quotient respects composition \cite[Proposition~4.6]{kaw}. The complementary parts of a surface motive are of abelian type.

Also, the canonical formula and Leray show that the Jacobian of a genus-one fibred K3 with smooth generic fibre is K3. We use the Jacobian result of Kawabe \cite[Theorem~1.4, Propositions~7.14, 7.19 and Theorem~8.2]{kaw}, which in particular identifies the transcendental Chow motives. It suffices to prove the comparison for the Jacobian.

\begin{lemma}\label{domin}
Let $X$ be a K3 over $k$. Suppose an integral surface $S$ has a dominant generically finite rational map to $X$ and a pencil with integral geometric generic fibre admitting a smooth projective model $W$. Either assume $J(W)$ supersingular, or assume the following.
\begin{enumerate}
\item An involution of $S$ over the pencil induces an involution on $X$ with rational quotient.
\item The minus part of $J(W)$ for this involution is supersingular.
\end{enumerate}
Here an action on a birational model suffices, and the minus part is the image up to isogeny of one minus the involution. Then $X$ has the comparison \eqref{compare}.
\end{lemma}

\begin{proof}
In the first case take the identity projector on the generic fibre. In the second take the minus projector. The latter acts as the identity on the pullback of $t_2(X)$. Indeed the plus projector on $X$ is zero there. On the open of the quotient where the map is a torsor, the graph followed by its transpose gives the orbit sum. The discrepancy on compactifying dies between transcendental projectors and the quotient's smooth model has zero transcendental part.

After finite extension of the function field of the pencil, use a smooth projective base curve $D$ and a smooth projective surface model $S'$ over $D$. One can take the smooth model of the geometric generic curve, an origin on it, the involution when present, and all the isogeny data below over such an extension. Resolve the surface and rational maps as needed \cite[Introduction, Theorem]{lipman}. The new surface still dominates $X$, and the action of the involution can be used via graph closures. Pullback followed by pushforward for the dominant map acts by its nonzero degree on $t_2(X)$. This follows on the finite flat open and allows inseparability.

On the generic curve with its origin, take the degree-one motive. Correspondences between degree-one curve motives are homomorphisms of Jacobians up to isogeny, with the corresponding choice of variance. Indeed a divisor on a product of pointed curves, normalized by subtracting its restrictions to the axes, is given by the map to the Picard variety and the universal line bundle. This identification respects composition by the action on divisors of degree zero. The chosen summand of the Jacobian is isogenous to a power of the fixed supersingular $E$ by the supersingular isogeny criterion \cite[\S1]{co}. Consequently the generic projector is a sum of composites of divisors through $E$. One may also use the outer degree-zero and degree-two projectors of $E$ for the two Tate parts. If the involution does not preserve the origin, take an invariant rational degree-one zero-cycle by averaging.

Close these divisors on $S'\times(D\times E)$ and its reverse, supported on equal base parameters. Their closures have codimension two. On shrinking $D$ the generic equalities spread to rational equivalences on the relative products. Their pushforwards give the ordinary compositions on the two outside copies of the open surface. Indeed in the triple product the equations equating the first and second, then second and third base parameters are transverse on the smooth open. After imposing them the intersection is the relative composition using the diagonal of the middle curve. The closures over the open outside parameters have no extra middle points above the deleted base, since both base equalities hold on their supports. By localization the error on the complete outside product is supported over curves on one side or the other. It vanishes between transcendental projectors.

It follows that $t_2(X)$ is a retract of a sum of copies of $t_2(D\times E)$. This last motive is a summand of $h^1(D)\otimes h^1(E)$. Indeed the other K\"unneth projectors in the product decomposition involve a point projector on at least one factor and hence have proper support on one side. Projecting the identity at the outer ends proves the retraction. This proves abelian type, since degree-one curve motives occur on the Jacobians.

In rational Chow motives over $k$ one has
\begin{equation}\label{unit}
               h^1(E)^{\otimes 2}(1)\simeq\idn^{\oplus4}.
\end{equation}
Indeed $E/\F_3$ has trace zero, so its Frobenius is scalar after squaring. Tate \cite[Main Theorem]{tate} and the elliptic polarization give rational divisor classes spanning all four directions after scalar extension. Choose four with nonsingular pairing matrix and invert it over $\Q$. This splits off four units. The projector on the remaining part is homologically zero and nilpotent by Kimura \cite[Proposition~7.5]{kim}, hence zero. Base change gives the identity over $k$.

Tensor the retraction with $h^1(E)(1)$ and apply \eqref{unit}. We obtain a summand of a sum of degree-one curve motives, hence the degree-one motive of an abelian subvariety of a product of Jacobians up to isogeny. Its first Betti number is $2(22-\rho(X))$. This proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{mixed} given Theorem~\ref{family}]
All data giving a comparison descend to some common finite extension, including the rational equivalences proving the identities. For the pair assertion only $V_X\otimes V_Y$ needs attention. Indeed, over an extension trivializing the divisor classes the K3 divisor theorem \cite[Theorem~1.5]{iik} excludes invariants in either transcendental factor separately. The remaining elementary classes descend by averaging. By \eqref{compare} and \eqref{unit},
\[
    h^1(J_X)\otimes h^1(J_Y)(1)
       \simeq \big(t_2(X)\otimes t_2(Y)(2)\big)^{\oplus4}.
\]
Thus Tate for divisors on abelian varieties \cite[Main Theorem]{tate} supplies all the required tensors.

In every degree on every mixed product the motive is a retract of a sum of twisted abelian motives. Include an invariant class by the splitting, apply the higher abelian Tate input \cite[Theorem~3.1]{milne} with \cite{hs,oai}, and apply the return correspondences. Trace divided by the degree of a common extension descends the assertion for any class fixed over any prescribed finite field of definition. Semisimplicity follows from the abelian splittings since a positive Frobenius power acts semisimply. For rational crystalline cohomology the argument transfers by taking dual rational cycles spanning the invariant spaces at an invertible prime. Their nonsingular intersection matrix gives the same number of independent crystalline classes. This number is the full algebraic multiplicity by Katz--Messing \cite[Theorem~1]{km}. After twisting, linear Frobenius is the identity on this span, and the semilinear fixed space follows by Witt descent.

Here is the lattice assertion explicitly. Choose representatives $\alpha_i$ of all inverse pairs of transcendental labels on a list, retaining separate coordinates for different surfaces. First pass to an extension on which the group they generate has no torsion, merging any labels that coalesce on one surface. Equivalently, for the separated lists below compute before powering and set
\[
            \Gamma=\{u\in\Z^I:\textstyle\prod_i\alpha_i^{u_i}
                                    \text{ is a root of unity}\}.
\]
A word for $u$ uses $|u_i|$ copies of the label space or of its opposite according to the sign. Define $\Lambda$ to consist of the indices $u$ admitting projected cycle classes on the two opposite blocks with nonzero intersection, over splitting coefficients. The projections are algebraic over these coefficients by the transcendental projectors and polynomials in Frobenius. Frobenius invariance up to finite extension gives $\Lambda\subset\Gamma$. For each $u\in\Gamma$ both full blocks consist of geometric Tate classes and they pair perfectly. The Tate assertion just proved supplies spanning cycles on both, giving $\Lambda=\Gamma$.
\end{proof}

\section{Supersingularity of three curve families}\label{sums}

Use smooth projective models. We may add a constant or subtract $H^3-H$ from the right side of an Artin--Schreier equation $w^3-w=R(t)$ over an algebraically closed field. We call the result of stripping powers of three from nonzero exponents in a polynomial or Laurent polynomial its reduction, taking the corresponding cube roots of coefficients and collecting terms. The same operation applies to principal parts at rational poles.

\begin{proposition}\label{sscurves}
Suppose $R$ is nonconstant after reduction. Put $U:w^3-w=R(t)$. The following Jacobians or parts of Jacobians are supersingular.
\begin{enumerate}
\item $J(U)$ for a polynomial with reduced positive support contained in $\{1,2,4,5\}$.
\item The minus part of $J(U\times_{\PP^1}\{s^2=t\})$ under change of sign of $s$, for a Laurent polynomial with reduced nonzero support contained in $\{-1,1,2,5\}$.
\item The minus part for $s^2=t^3-t$, when the reduction has at most simple poles at $0,1,-1,\infty$ and no other poles.
\end{enumerate}
In each fibre product the notation means its smooth projective normalization.
\end{proposition}

\subsection{Passage to sums}

Work first over finite fields of definition of the reduced equations. Enlarging such a field is permitted. For $q=3^n$ denote by $\chi$ the quadratic character on $\F_q$, extended by zero, and use
$\psi(x)=\zeta_3^{\Tr_{\F_q/\F_3}(x)}$ with $\zeta_3$ a primitive cube root of unity. Normalize $v(3)=1$ at a place over three. We shall prove, over every finite extension of a suitable field of definition, that
\begin{equation}\label{estimate}
            v\left(\sum_t\eta(t)\psi(R(t))\right)\ge n/2
\end{equation}
for both $R$ and $-R$. In the three cases the domains are the affine line, the multiplicative group and the affine line minus $\F_3$. The weights $\eta$ are respectively $1,\chi(t),\chi(t^3-t)$.

Here is the justification. A regular value $r$ gives $1+\psi(r)+\psi(-r)$ rational solutions to the additive equation. A reduced pole has one point above it by total ramification, since its order is prime to three. In the first case the negative trace on $H^1$ is the sum of the two additive sums. In the other cases subtract the counts on $U$ from the counts on the quadratic cover. The invariant part of $H^1$ is the pullback from $U$ by the trace projector. The branch points contribute nothing to the difference, even if a branch point is a pole. Indeed on $U$ the pulled-back quadratic function has odd order at such a pole, and elsewhere over a branch point the additive map is unramified. Off the branch points the difference is the sum of the two twisted sums and the sum of the weight alone. The latter is zero in case two and is the negative elliptic trace of $E$ in case three. Its valuation is at least $n/2$.

These estimates on all power sums force all slopes at least $1/2$. For a fixed defining field of size $q_0$, normalize each Frobenius eigenvalue by $\sqrt{q_0}$. The power-sum generating series has bounded coefficients at three and cannot have a pole in the open unit disc. It has a pole at every inverse normalized eigenvalue since multiplicities do not cancel in characteristic zero. Thus the bound holds, and duality gives equality. For arbitrary algebraically closed $k$, spread the reduced equation, smooth projective model and the indicated maps and involutions over an integral finite-type base over $\F_3$, shrinking to have smooth fibres with the same pole orders. In the twisted case take the connected image of one minus the involution on the Jacobian, an abelian scheme after shrinking. Every closed fibre is supersingular by the finite-field argument. Closedness of the supersingular locus by Grothendieck--Katz \cite[Theorem~1.20]{co} proves the same at the geometric generic point.

\subsection{The polynomial and Laurent estimates}

We give the digit argument to make explicit the difference introduced by the twist. This is a simple case of the divisibility method for additive sums, for which see also Blache \cite{blache}. Let $\omega$ be the Teichm\"uller character and $s_3$ the ternary digit sum. For $0<j<q-1$,
\[
        G_j=\sum_{x\ne0}\omega(x)^{-j}\psi(x),\qquad
                             v(G_j)\ge s_3(j)/2 .
\]
Indeed $v(G_1)\ge1/2$ by reduction modulo $\zeta_3-1$, and $G_{3^i}=G_1$ in range. When $i,j$ are positive with $i+j<q-1$ and no digit carries, grouping terms by the sum of their arguments gives $G_iG_j=J_{i,j}G_{i+j}$. The Jacobi factor reduces to
\[
   \sum_x x^{q-1-i}(1-x)^{q-1-j}
            =(-1)^{i+1}\binom{q-1-j}i\ne0
\]
by expanding in characteristic three digit by digit. This proves the bound by adding individual digits. For $j=0$ one has $G_0=-1$.

Ignore the constant phase. Fourier-expand each factor $\psi(a_dt^d)$ for nonzero coefficients and $t\ne0$ in powers of $\omega(t)$. Index $0\le j_d<q-1$ gives exponent $d j_d$, with coefficient $G_{j_d}\omega(a_d)^{j_d}/(q-1)$. Summing over $t$ forces $\sum d j_d$ congruent to zero or $(q-1)/2$ modulo $q-1$ according to absence or presence of the twist. In the untwisted case the all-zero term combined with $t=0$ is $1+(-1)^r/(q-1)^{r-1}$ for $r$ nonconstant terms, divisible by $q$. It remains to check $\sum s_3(j_d)\ge n$ for the other terms.

Pad missing exponents by zero indices. Let $b=1,2$ in cases one and two respectively. Rotate each $j_d$ by multiplying by three modulo $q-1$. The successive states and the transition, with $a_d'$ the leading ternary digits, are
\[
       x=\frac{b\sum d j_d}{q-1},\qquad
       y=3x-b\sum d a_d',\qquad c=\sum a_d' .
\]
In case one the states are integers $1,\ldots,11$. In case two they are odd integers $-1,1,\ldots,15$. The congruences and nonzero condition persist in the rotation. Use the following potentials in increasing state order.
\[
\begin{array}{crl}
 \toprule
 b&\text{edges}&\phi\\
 \midrule
 1&297&0,\ 0,\ 1,\ 1,\ 1,\ 1,\ 1,\ 1,\ 2,\ 1,\ 1\\
 2&243&1,\ 0,\ 1,\ 1,\ 1,\ 2,\ 2,\ 2,\ 2\\
 \bottomrule
\end{array}
\]
For each state and each of the $3^4$ digit choices, discard $y$ outside the state list. The remaining edges satisfy
\[
                         c+\phi(y)-\phi(x)\ge1
\]
by substitution. The loop in \texttt{anc/verify.py} reproduces this small check. Summing over $n$ rotations gives the bound and hence \eqref{estimate} for the first two cases.

\subsection{The four branch points}

In the third case suppress a constant and write
\[
 R(t)=a t+\sum_{c\in\F_3}\frac{a_c}{t-c}.
\]
Enlarge the defining field so that $b_c^2=-a_c$ for each $c$. Put $G=\sum_x\psi(x^2)$, so $G^2=\chi(-1)q$ by the quadratic Gauss identity. For $t\ne c$ completing the square gives
\[
  G\chi(t-c)\psi(a_c/(t-c))
       =\sum_{x_c}\psi((t-c)x_c^2+2b_c x_c).
\]
Multiply the three identities and extend the sum to all $t$ on the right. After division by $G^3$ each extra term has valuation at least $n/2$, since one factor is zero or $q$ and each other factor has valuation $n/2$. Orthogonality in $t$ gives the extended expression
\begin{equation}\label{gauss}
     \frac{q}{G^3}\sum_{\sum x_c^2=-a}
                \psi\left(-\sum c x_c^2+2\sum b_c x_c\right).
\end{equation}
Set $x_c=u+c v+c^2 w$. This is invertible and in characteristic three
\[
       \sum x_c^2=uw-v^2-w^2,\qquad
       -\sum c x_c^2=-(u+w)v .
\]
Write the linear term as $L u+M v+N w$. For $w=0$ we have $v^2=a$, and summing over $u$ gives zero or $q$ for each $v$. For $w\ne0$ eliminate $u=(v^2+w^2-a)/w$. The phase becomes
\[
     -v^3/w+(w+a/w+M)v+(L/w)v^2+(L+N)w-La/w .
\]
In the trace replace $-v^3/w$ by $-v/w^{1/3}$. When $L=0$ the $v$-sum is again divisible by $q$. Otherwise another completed square, with $4=1$, gives for this part of \eqref{gauss}
\[
 \frac{q\chi(L)}{G^2}\sum_{w\ne0}\chi(w)
  \psi\left((L+N)w-La/w-\frac{w}{L}(w+a/w+M-w^{-1/3})^2\right).
\]
The prefactor is a unit. Put $w=z^3$, preserving the character. The exponents are among $9,6,5,3,2,1,0,-1,-3$, which reduce to the Laurent support of case two. The same bound covers a constant phase since the character then sums to zero. This proves \eqref{estimate} and finishes Proposition~\ref{sscurves}.

\section{Factoring a Weierstrass coefficient}\label{equations}

The fundamental line bundle in \eqref{model} is $\OO(2)$. We use the elliptic surface conventions of \cite[\S\S4, 6 and 12]{ss}. The Hasse section, measuring relative Frobenius on $R^1 f_*\OO=\OO(-2)$, is $C$. For example, a local principal part generating the latter line at the section is $y/x$. Cubing gives
\[
               (y/x)^3=y+C(y/x)+\text{regular terms at the section}.
\]
The boundary of $y$ is zero since $y$ is regular away from the origin on the affine Weierstrass surface. The formula at the smooth generic fibre determines the map of line bundles everywhere. Thus absolute Frobenius on $H^2(\OO)$ acts via $t^{-1}\mapsto t^{-3}C(t)$ in the two-chart calculation of $H^1(\OO(-2))$. Its scalar is the coefficient of $t^2$. We use the height-one criterion for K3 surfaces \cite[Theorem~5.1]{gk} and the slope formula \cite[Proposition~6.17]{lied}. If working with a torsor, the equality of heights also follows from the Chow isomorphism with the Jacobian and crystalline realization.

When $C=0$ the elliptic generic fibre has $j=0$ and becomes isomorphic to $E$ after a finite extension, so Lemma~\ref{domin} applies. For nonzero $C$ with vanishing $t^2$ coefficient one can use the normal forms
\[
                         1,\quad t,\quad t^3-t.
\]
Indeed the binary quartic is a sum of products of cubes of linear forms with linear forms. In rank one it is $L^3 M$. In rank two the two partial derivatives have no common projective zero since they are independent cubes, so the four roots are distinct. Put three roots at $0,1,\infty$. The special shape of the form is preserved under the coordinate change and forces the remaining root to be $-1$. Constant scaling of $x,y$ absorbs the scalar.

For $C\ne0$ put
\begin{equation}\label{invariant}
           N=A^3-A^2 C^2+B C^3,\qquad F=N/C^6 .
\end{equation}
The translated and scaled equation below gives $j=-1/F$. In particular $F\ne0$. We will call a support \emph{allowed} in the table below if every nonzero exponent becomes one in the indicated set after dividing off powers of three. This is a condition on the individual exponents before combining terms.

\begin{theorem}\label{factor}
Suppose $F=P Q$ for rational functions of $t$ satisfying the corresponding row below, in the chosen base coordinates.
\[
\begin{array}{cl}
\toprule
 C&\text{condition on both }P,Q\\
\midrule
 1 &\text{polynomials with allowed support }\{1,2,4,5\}\\
 t &\text{Laurent polynomials with allowed support }\{-1,1,2,5\}\\
 t^3-t &\text{poles only at }0,1,-1,\infty,\text{ with polar exponents powers of three}\\
\bottomrule
\end{array}
\]
Use the parameters $t-c$ and $1/t$ in the last row. Then the comparison holds.
\end{theorem}

\begin{proof}
Put $s^2=C$, using $s=1$ in the first row. Translate and scale by
\[
              x=C X+A/C,\qquad y=C s V .
\]
The result is $V^2=X^3+X^2+F$. On a covering surface set
\[
     X=w^2-1,\qquad V^2=(w^3-w)^2+F,\qquad
                 \lambda P=V+w^3-w .
\]
The sextic on the right is separable since $F\ne0$ and $(w^3-w)'=-1$. The cover is integral, dominates the original surface and is generically finite over it. Taking the difference of the two factors of $F$ gives a second pencil
\begin{equation}\label{pencil}
                  w^3-w=(\lambda P-Q/\lambda)/2 .
\end{equation}
Indeed the inverse has $2V=\lambda P+Q/\lambda$, and $\lambda$ is transcendental over $k(t,s)$.

If either factor is nonconstant, reduction over $\overline{k(\lambda)}$ leaves a pole. At each exponent the possible contributions from a principal part involve distinct powers $\lambda^{1/3^i}$ or $\lambda^{-1/3^i}$. They cannot cancel identically. The reduced equation is a nontrivial cyclic cubic extension which remains a field after the quadratic base change. This proves geometric integrality of the generic curve. In the first row its Jacobian is supersingular by Proposition~\ref{sscurves}. In the other two rows change the sign of $s$ fixing $w,V,t$. This fixes $\lambda$ and induces fibre inversion downstairs, with rational quotient in coordinates $x,t$. Proposition~\ref{sscurves} gives supersingularity of precisely the required minus part. Lemma~\ref{domin} now applies. If both factors are constant the original surface is dominated after the indicated base change by the product of a constant elliptic curve and a rational curve or $E$. Apply Lemma~\ref{domin} using the latter factor as fibre.
\end{proof}

In particular, when $C=1,A=0$ any nonzero $B$ of degree at most twelve admits a factorization into polynomials of degrees at most six. This proves the comparison for \eqref{three} as soon as minimality is checked.

\section{Nine parameters for each fixed pair of coefficients}\label{families}

We finish the proof of Theorem~\ref{family}. The changes putting $C$ in normal form are invertible on the corresponding coefficient spaces. Keep $C,A$ fixed. In each case we construct $P,Q$ and define
\begin{equation}\label{recover}
                    B=(C^6P Q-A^3+A^2 C^2)/C^3 .
\end{equation}
Discard zero and constant products. The following local observation will be useful. After completing the square, a nonminimal integral cubic at a uniformizer $z$ would require a translation $x\mapsto x+r$ making the quadratic, linear and constant coefficients divisible by $z^2,z^4,z^6$ respectively. This follows from the changes of coordinates between Weierstrass equations preserving the section, since completing the square removes the linear changes in $y$. The translation must be integral, for otherwise $r^3$ is the unique term of lowest valuation in the new constant coefficient. At simple zeros or units of $C$ minimality is therefore automatic. At infinity the integral fibre coordinates use $z=1/t$ and coefficients $z^4 C,z^8 A,z^{12}B$ evaluated at $1/z$.

\subsection{One Hasse zero}

For $C=1$ choose a monic polynomial $P$ of degree twelve with arbitrary lower coefficients in degrees $0,1,2,3,4,5,6,9$. Put
\[
           Q=\operatorname{quo}(A^3-A^2,P)+q_0 ,
\]
where $\operatorname{quo}$ is the polynomial quotient and $q_0$ is free. Then $\deg B\le12$ by division. The coefficients of $Q$ in degrees $11,10,8,7$ vanish, by descending comparison in degrees $23,22,20,19$ of $P Q$. Indeed only cube degrees can occur in $A^3-A^2$ above sixteen, and the only degrees above six allowed in $P$ are twelve and nine. Thus Theorem~\ref{factor} applies.

If $\deg A\ge5$, the linear coefficient at infinity has order less than four, untouched at leading order by an integral translation since $C$ there has order four. Otherwise $Q$ is constant, say $q\ne0$, and a global translation by $A$ gives coefficients $1,0,qP$. At infinity an attempted further translation killing the constant modulo $z$ must be a unit. Its square times $z^4$ then contributes a nonzero term in degree four, which cannot cancel since the cube has only cube degrees and $P$ has no term in degree eight. This proves minimality.

\subsection{Two Hasse zeros}

For $C=t$ translate $x$ by a polynomial of degree at most four to put
\[
                  A=a_0+a_6t^6+a_7t^7+a_8t^8 .
\]
Indeed the linear coefficient changes by $-t$ times the translation. The change to $B$ is by a fixed polynomial of degree at most twelve and can be undone. We require $P,Q$ supported on
\[
                   I=\{-3,-1,0,1,2,3,5,6,9\},
\]
with coefficients $p_i,q_i$. Set $p_9=1$, choose the other eight freely with $p_{-3}\ne0$, and choose $q_0$ freely. Use the following order.
\[
\begin{aligned}
 q_9&=a_8^3, & q_6&=a_7^3-p_6q_9,\\
 q_5&=-p_5q_9, & q_3&=a_6^3-a_8^2-p_6q_6-p_3q_9,\\
 q_2&=-2a_7a_8-p_2q_9-p_5q_6-p_6q_5,
  & q_1&=-a_7^2-2a_8a_6-p_1q_9-p_5q_5,\\
 q_{-3}&=a_0^3/p_{-3}, & q_{-1}&=(-a_0^2-p_{-1}q_{-3})/p_{-3}.
\end{aligned}
\]
The degrees in $I+I$ outside $[-3,9]$ are exactly $-6,-4,10,11,12,14,15,18$. The equations match the coefficients of $P Q$ with those of $A^3/t^6-A^2/t^4$ in these degrees. Hence $B$ is a polynomial of degree at most twelve.

At infinity $C$ has order three. If any of $a_6,a_7,a_8$ is nonzero, the linear coefficient has order at most two and its leading term persists. Otherwise $Q=q_0+q_{-1}/t+q_{-3}/t^3$. Choose $q_0\ne0$. The constant coefficient at infinity is then a unit. Divisibility of the translated linear coefficient by $z^4$ would force $z\mid r$, incompatible with cancellation of that unit.

\subsection{Four Hasse zeros}

For $C=t^3-t$ use local coordinates $r=t-c$ at $c\in\F_3$ and $r=1/t$ at infinity. In the corresponding frames write $C=\kappa r+O(r^3)$ and let $a$ be the value of $A$. Thus $\kappa=-1$ at the finite zeros and $\kappa=1$ at infinity. Prescribe principal parts
\[
            P\sim p_3/r^3+p_1/r,\qquad Q\sim q_3/r^3+q_1/r
\]
independently at each zero. Choose $p_3\ne0$ and $p_1$ freely, normalizing one of the four $p_3$ to one. Set
\[
             q_3=\frac{a^3}{\kappa^6 p_3},\qquad
             q_1=\frac{-a^2/\kappa^4-p_1q_3}{p_3}.
\]
Partial fractions leave two more free constants. The equations cancel the constant and quadratic coefficients of the numerator in \eqref{recover} at each point. The linear term vanishes automatically. Thus $B$ is regular as a section of $\OO(12)$, also when some $a$ are zero. Minimality follows from simplicity of all the Hasse zeros.

\subsection{Dimension and the K3 condition}

All three constructions give nine parameters and nonconstant $P Q$ for a general choice of the constant in $Q$. Every resulting nonconstant product determines only finitely many normalized $P$. In fact the pole divisor of $P$ is fixed, and all its zeros are away from that divisor, where $Q$ is regular. They belong to the finite zero divisor of $P Q$. The prescribed leading coefficient then fixes $P$ for each such choice, and $Q$ follows. This proves the dimension assertion by the fibre dimension theorem. All the surfaces are minimal elliptic models with section and fundamental line $\OO(2)$, so their smooth relatively minimal surfaces are K3 by the canonical formula \cite[Theorem~6.8]{ss} and Leray. The factors pass Theorem~\ref{factor} in each row. This proves Theorem~\ref{family}.

The four-point condition imposes a real restriction. For example, if $F$ has sixfold poles at all four points and twenty-four simple zeros, a factorization with both pole orders bounded by three has only finitely many possible divisors of $P$. Suppressing the quadratic principal parts constrains this finite list. The nine-parameter construction makes no generic assertion in the full space of thirteen coefficients.

\section{Exact dimensions of the factorization loci}\label{limits}

We can quantify the loss in the thirteen-dimensional space of coefficients without any degree cutoffs on the factors.

\begin{proposition}\label{sharp}
Fix the indicated normal form of $C$ and write $a_i=[t^i]A$. The set of $B$ with $F\ne0$ passing that row of Theorem~\ref{factor} has the following dimension. All lower bounds hold already for minimal K3 models of nonconstant $j$.
\[
\begin{array}{clc}
\toprule
 C&\text{condition}&\text{dimension}\\
\midrule
1&\deg A\le4\text{ or } A=0&13\\
 &\deg A\in\{5,6\}&11\\
 &\deg A\in\{7,8\}&9\\
\midrule
t&a_6=a_7=a_8=0&11\\
 &a_6\ne0,\ a_7=a_8=0&10\\
 &a_7\ne0\text{ or }a_8\ne0&9\\
\midrule
t^3-t&\text{all }A&9\\
\bottomrule
\end{array}
\]
\end{proposition}

\begin{proof}
In each case the constructions of Section~\ref{families} give the bound from below when the answer is nine. We use the same finite-fibre argument for the additional lower bounds. For upper bounds we take dimensions of closures. Families with fixed pole and degree bounds give constructible images by the coefficient equations.

\smallskip\noindent
\textit{One zero.}
When $\deg A\le4$ or $A=0$, every $F=A^3-A^2+B$ splits into two polynomials of degrees at most six. After translating by $A$, the constant term has a nonzero linear coefficient at infinity for general $B$. No integral translation cancels it. This gives the first row.

For $d=\deg A\ge5$, write $s$ for the smaller degree and make that factor monic. The larger degree is $3d-s$. The possible exponents through $24$ are
\[
                   0,1,2,3,4,5,6,9,12,15,18.
\]
Thus the possible $s$ are $0,3,6$ for $d=5$, the same with $9$ added for $d=6$, then $3,6,9$ for $d=7$ and $6,9,12$ for $d=8$. Once the smaller factor is chosen, the coefficients above degree $12-s$ in the larger are fixed by division. The initial bounds for $s=0,3,6,9,12$ are respectively $9,11,13,11,9$. For $s=6$ the vanishing in product degrees $3d-1,3d-2$ forces coefficients five and four of the smaller factor to vanish. For $d\ge7$ the vanishing in degrees $3d-4,3d-5$ then kills its coefficients two and one. These last two equations for $d\ge7$ and $s=9$ kill coefficients five and four of the smaller factor. For $d=7$ and $s=3$, degrees $20,19$ kill coefficients two and one. This proves the upper bounds.

For $d=5$ use a monic sextic with lower terms in degrees zero through three, times a polynomial $a_5^3 t^9$ plus arbitrary terms of degrees at most six. For $d=6$ use two factors of degree nine with leading coefficients $1,a_6^3$ and lower terms of degrees at most six. Choose the first seven lower coefficients freely. In the other factor, terms of degrees six, five and four are determined in succession by product degrees fifteen, fourteen and thirteen. The other four are free. These constructions have eleven parameters and the linear term has order less than four at infinity.

\smallskip\noindent
\textit{Two zeros.}
Make the same translation as in Section~\ref{families}. We have
\[
 F=A^3/t^6-A^2/t^4+B/t^3,\qquad
 A=a_0+a_6t^6+a_7t^7+a_8t^8.
\]
The coefficients outside $[-3,9]$ are fixed. The smallest exponent is $-6$ if $a_0\ne0$, and at least $-3$ otherwise. The largest exponent $H$ is $18,15,12$ if the largest nonzero index among $8,7,6$ is $8,7,6$, respectively. Otherwise $H\le9$.

The negative exponents allowed are negatives of powers of three and the positive ones are $u\,3^i$ for $u=1,2,5$. If one factor starts at $-m$ for $m\ge27$, the other is supported in $[m-6,m+18]$. For $m=27$ this gives only $27,45$, so the first can use only $-27,-9$. For $m\ge81$ only $m$ occurs in the second and the first also has just one term by the width bound of $24$. Thus these cases contribute at most three dimensions. Any largest exponent exceeding $27$ requires such a shift.

For all other cases the supports are contained in
\[
                I=\{-9,-3,-1,0,1,2,3,5,6,9,15,18,27\}.
\]
Take exact extremal exponents $a,b$ for $P$ and $c,d$ for $Q$. Let $U=I\cap[a,b]$ and $W=I\cap[c,d]$, with $p_b=1$. An upper bound is
\[
 |U|+|W|-1-\#\{k>9:k\in(U+d)\cup(b+W)\}.
\]
Reading down from the top product coefficient, each indicated equation determines a newly occurring coefficient with nonzero multiplier. When both factors introduce one, choose either. The first equation, if needed, determines $q_d$.

If $a_0\ne0$, reduce this bound by one for each $j=0,2$ such that
\[
    a+j\in U,\quad a+j<b,\quad a+j+d\le9
    \quad\text{or}\quad
    c+j\in W,\quad c+j<d,\quad c+j+b\le9.
\]
Indeed use the coefficient at $-6+j$, reading up from the bottom. The chosen variable does not occur in the upper equations and has nonzero multiplier. The table gives the maxima of this count. For direct verification take $b,d\in I$ in the listed order, range over $a,c\in I$ with $a\le b,c\le d$, and keep $a+c=-6$ or $a+c\ge-3$ in the respective columns. For the first row use every $b+d\le9$. The script \texttt{support.py} performs this enumeration.
\[
\begin{array}{clcc}
\toprule
 H&(b,d)&a_0\ne0&a_0=0\\
\midrule
 \le9&\text{all}&11&11\\
 12&(-3,15),(3,9),(6,6)&7,9,11&7,9,11\\
 15&(-3,18),(0,15),(6,9)&7,7,9&7,9,9\\
 18&(-9,27),(0,18),(3,15),(9,9)&4,8,8,9&4,9,8,9\\
\bottomrule
\end{array}
\]
In the case $H=12$ with $b=d=6$, product degrees eleven and ten give $p_6 q_5+p_5q_6=p_5q_5=0$ since degree four is absent. Thus $p_5=q_5=0$. Every case reaching eleven in that entry allows both degree-five coefficients. Neither is a bottom pivot and the single top pivot for degree eleven can be replaced by the two vanishings. This gives the required bound ten.

For $H\le9$ allow $P$ on $I\cap[-3,6]$ with $p_6=1$, $p_{-3}\ne0$. When $a_0\ne0$, take $q_{-3},q_{-1}$ fixed by the product coefficients at $-6,-4$. Otherwise take neither. Add four free coefficients in degrees zero through three of $Q$ with $q_3\ne0$. This gives eleven parameters. At infinity the constant term is a unit. Divisibility of the translated linear term by the fourth power would require a translation vanishing there and so could not kill the unit. For $H=12$ use the same construction with $p_5=0$ and add $q_6=a_6^3$. This gives ten parameters and the linear term has order two.

\smallskip\noindent
\textit{Four zeros.}
Call a point active when $A$ is nonzero in its local frame. There $F$ has pole order six, zero coefficient in order five and nonzero coefficient in order four. When both factors have pole order three their principal parts together have at most two parameters, since these product coefficients determine the second principal part from the first. Otherwise one factor, say $P$, has a pole of order $m=3^i\ge9$ and $Q$ a zero of order $b=m-6$. The coefficients of $Q$ at $b+1$ and $b+2$ are respectively zero and nonzero. As $3\mid b$, $dQ$ has a zero of order $b+1$. Its only possible poles are at most double at the other three points. It is nonzero and has at most four zeros with multiplicity. Hence $m=9$ and this pattern occurs at most once with $P$ the polar factor. The same holds with the roles exchanged.

At an inactive point $F$ has pole order at most three. If neither factor has pole order greater than three, the two principal parts again have at most two parameters, since a triple pole requires the other factor regular. Suppose first there is no larger pole at an inactive point. Each of the $r\le2$ exceptional active points contributes three polar coefficients, of orders nine, three and one, and requires the other function to vanish there. These $r$ vanishings determine $r$ distinct additive constants. Subtracting one for reciprocal scaling gives
\[
                       2(4-r)+3r+2-r-1=9.
\]

If $P$ has pole order $m\ge9$ at an inactive point, $Q$ vanishes to order at least six. Its differential vanishes to order at least six since six is divisible by three. By the same zero bound $Q$ is a cube. Cube products $F$ have no active points and are cubes of functions with at most four simple poles. They contribute at most five dimensions. Otherwise $P$ is not a cube, so $Q$ cannot have a large pole at an inactive point. Also only $Q$ can have a pole of order nine at an active point, by the nonzero differential condition just proved. Its total pole degree is at most $9+3+3=15$, whence $m\le18$ and $m=9$.

Let $r$ now count the inactive points with a pole of order nine of $P$. There are at most two by the zero budget of $Q$. They give three parameters each. At every other point there are at most two, even when $Q$ has a pole of order nine since it is a cube. One zero fixes its constant. If $r=2$, $Q$ has at least twelve zeros with multiplicity and at most two polar points. It must have a pole of order nine at an active point. This forces a zero of $P$ and fixes the other constant. The same count gives nine. Outside the cube locus there are only finitely many pole patterns. This completes the proof.
\end{proof}

\subsection{Rigidity under rational substitutions}

\begin{proposition}\label{moving}
In the four-point case suppose $F$ has sixfold poles at all four points and twenty-four simple zeros. Take any nonconstant rational substitution $t=r(T)$ over $k$ and any rational function $v$ of $T$ over an algebraically closed extension of $k$, with $v\notin k(T)$. Suppose
\[
                         v-F(r(T))/v
\]
has after additive reduction only simple poles in a fixed set of at most four $k$-points. Then $r$ has separable degree one and $F$ already passes the last row of Theorem~\ref{factor}.
\end{proposition}

\begin{proof}
Call a point moving if it is not defined over $k$. At a moving pole or zero of $v$, just one of $v,F(r)/v$ has a pole, of order $m$ divisible by three. Its differential has pole order at most $m/3+1$, since its polar part comes from an additive coboundary. Write $v=P_0 R^3$ with $P_0\in k(T)^*$, possible by factoring the divisor because all moving multiplicities are divisible by three. At a moving pole, $dP_0$ if nonzero is regular and nonvanishing. This would give pole order $m>m/3+1$ for $dv$. Thus a moving pole forces $v$ to be a cube. Likewise a moving zero forces $F(r)/v$ to be a cube.

If $F(r)$ is also a cube in this situation, take cube roots of both terms. The reduced class is unchanged and this operation can be repeated only finitely often on the nonconstant product. When the product is no longer a cube, moving poles and zeros cannot both occur. At a moving pole of $v$, its cube root still has no moving zeros and is locally trivial modulo additive coboundaries there. The same argument forces that cube root to be a cube. Infinite division of the pole order is impossible. Interchanging the terms rules out moving zeros.

It follows that $v=\lambda P(T)$ with $P\in k(T)$ and $\lambda$ transcendental over $k$. Put $Q=F(r)/P$. The distinct powers $\lambda^{\pm1/3^i}$ in principal-part reduction show that $P,Q$ have poles only at the prescribed points, with orders in their principal parts powers of three. In particular the four poles downstairs have at most four inverse images in total. For separable degree $d$ the different bound in Riemann--Hurwitz gives at least $4d-(2d-2)$ distinct inverse images by factoring off the purely inseparable part. Hence $d=1$.

After a fractional linear change and conjugation of coefficients by a field automorphism we have $F^{3^j}=P Q$ with this same polar condition. The condition is unchanged by the choice of local parameter, since a pole term of order $3^i$ is the $3^i$-th power of a simple one. If $j>0$ and the factors are not both cubes, logarithmic differentiation gives
\[
                            P/Q=-dP/dQ .
\]
Both differentials have poles at most double at the four points and no others. Their ratio has degree at most six as a quotient of sections of a line bundle of that degree. Each of the twenty-four zeros of $F$ has odd multiplicity in $P Q$, however, so is a zero or pole of the ratio. This forces degree at least twelve. Thus both factors are cubes and taking cube roots preserves the polar condition. Induction proves the claim.
\end{proof}

The proposition concerns rational substitutions in the two factors of the difference of squares, keeping the simple-pole target. It leaves open other coverings or different supersingular families with higher reduced poles.

\section{Five point-count certificates}\label{counts}

In addition to the three rows of \eqref{three} we use two surfaces $D,T$, with $D$ now denoting the surface and not a base curve. Both have equation \eqref{model}. Their coefficients are as follows.
\begin{align*}
 C_D&=t^3-t, & A_D&=2t^8+2,\\
 C_T&=1, & A_T&=2t^8+t^7+2t^6+t^5,\\
 B_D&=t^{12}+2t^{11}+2t^{10}+t^7+t^5+t^3+2t+1,\\
 B_T&=2t^{12}+2t^{11}+2t^8+t^5+t^3+2t^2+2t+2 .
\end{align*}
The following polynomials factor the corresponding numerators $N$ in \eqref{invariant}.
\[
\begin{aligned}
 P_D&=t^{12}+2t^7+t^6+2t^5+2t^3+2,\\
 Q_D&=2t^{12}+2t^{10}+t^9+t^8+t^7+t^5+t^2+1,\\
 P_T&=t^{12}+t^5+2t^4+t^3+2t^2+1,\\
 Q_T&=2t^{12}+t^9+2t^6+t^5+t^4+t^3+t^2+2t+2 .
\end{aligned}
\]
Use $P_D/C_D^3,Q_D/C_D^3$ in Theorem~\ref{factor}. Both numerator derivatives vanish at $0,1,-1$, and both degree-eleven coefficients vanish, eliminating quadratic poles. The polynomials for $T$ use the first row directly.

\begin{proposition}\label{models}
The five models are smooth elliptic K3 surfaces and have the comparison. Their geometric Picard numbers and heights, in the order $X_2,X_3,X_5,D,T$, are respectively
\[
                         (2,2,2,2,10),\qquad (2,3,5,6,2).
\]
For each of the first four the geometric automorphism group has order two.
\end{proposition}

\subsection{The models and the counts}

The homogeneous discriminant is a nonzero multiple of $N$. For $D,T$ its degree on the finite chart is twenty-four, it is squarefree, and it has no common zero with $C$. At each zero the cubic has a double and a simple root. Simple discriminant vanishing gives a smooth total space. For the first three rows $B_h$ is squarefree of degree twelve and all its finite zeros likewise give simple nodal fibres. At $z=1/t$ the equation in the infinity chart is
\[
                     Y^2=X^3+z^4X^2+z^{12}B_h(1/z).
\]
The cusp is on a smooth surface because the coefficient of $z$ in the constant term is one. The sections are smooth in the cubic completions and all fibres are integral. This proves the K3 assertion by the canonical formula and Leray and proves the comparison by Theorem~\ref{family}. All the asserted polynomial identities and gcd checks are reproduced in \texttt{anc/verify.py}.

Write $s_n=\#X(\F_{3^n})-(3^n+1)^2$ for any row. The trace formula identifies this with the untwisted power sum on the complement of section and fibre. Indeed both divisor classes are defined over $\F_3$. The ten counts needed are
\begin{equation}\label{countsdata}
\begin{array}{r|rrrrr}
 n& X_2& X_3& X_5& D& T\\
 \midrule
 1&-3&6&-3&6&-6\\
 2&-3&18&9&18&24\\
 3&-81&-81&-27&-27&-27\\
 4&-171&270&81&162&-144\\
 5&-918&486&-648&-729&54\\
 6&2727&-4131&-729&2187&297\\
 7&-1620&-4131&-2187&-10935&8100\\
 8&25677&16038&6561&-21870&23976\\
 9&-21870&-37179&-78732&39366&50301\\
 10&-448578&-56862&-301806&-177147&249804
\end{array}
\end{equation}

For reproducibility we describe the exact arithmetic in \texttt{anc/count.py}. The quantity $s_n$ sums the fibre character sums
$\sum_x\chi(x^3+C x^2+A x+B)$ over the projective base, using the infinity chart at the last point. This includes the singular fibres, which have no extra resolution components. If $C=0$ count directly. Otherwise translate by $A/C$, scale $x$ by $C$ and use
\begin{equation}\label{fourier}
     \sum_x\chi(x^3+x^2+b)
                =\sum_{u\ne0}\psi(ub-1/u),\qquad b=F(t).
\end{equation}
The original sum is $\chi(C)$ times this value. To see the identity, expand the quadratic character by $G^{-1}\sum_{u\ne0}\chi(u)\psi(u\,\cdot\,)$. In the inner sum replace $ux^3$ by $u^{1/3}x$ under the trace and complete the square. The Gaussian factor cancels and the extra phase is $-u^{-1/3}$, of trace equal to that of $-1/u$.

The code checks that multiplication by a polynomial generator from $1$ exhausts the nonzero vectors in each ternary algebra. Hence these algebras are fields. A ternary Fourier transform stores the weights $\psi(-1/u)$ at the dual indices $(\Tr(ut_i))_i$ for the power basis $t_i$. All operations are integral in the basis $1,\zeta_3$. The transform gives \eqref{fourier} for all $b$ at once. Count one representative per Frobenius orbit with its length and check every fibre also by direct enumeration through degree four.

\subsection{From counts to splitting fields}

Put $U_0=1$ and $iU_i=-\sum_{j=1}^i U_{i-j}s_j$ for $1\le i\le10$. Each $U_{10}$ is nonzero, so the reciprocal sign on the normalized twenty-dimensional complement is positive by duality. The first eleven coefficients of its monic characteristic polynomial, in descending order, are $U_i/3^i$ by Newton's identities. Reflect them to complete the polynomial. For $T$ divide out
\[
                          (x-1)^2(x+1)^2(x^4+1).
\]
Denote the result by $f$, with no division for the first four rows. Set $f=x^m\Phi(x+x^{-1})$ with $m=10$ or $6$. In every case $3\Phi$ is integral.

The table lists primes of squarefree reduction of $3\Phi$ with the stated degree patterns and a representative $\Delta$ of the discriminant squareclass. The last column is the positive integer square root of $\disc(3\Phi)/\Delta$.
\begin{equation}\label{primes}
\begin{array}{c|rrr|rr}
 &10&1,9&1,2,7&\Delta&\text{root}\\
 \midrule
 X_2&5&59&7&12922118447073&121\\
 X_3&5&13&31&1031373976413&1452\\
 X_5&17&23&151&48640604210&21780\\
 D&5&149&139&209414641818&5508
\end{array}
\end{equation}
For $T$ the polynomial is
\[
              3\Phi=3x^6+6x^5-10x^4-21x^3+5x^2+13x+1 ,
\]
with patterns $6$ and $1,2,3$ at $11$ and $29$ respectively. The computations use only gcds with $x^{p^i}-x$ and a resultant determinant. In particular each $\Phi$ is irreducible. By the Weil bounds its roots are real in $[-2,2]$ and irreducibility excludes either endpoint. Thus $x^2-zx+1$ for a root $z$ is irreducible over the real field $\Q(z)$, proving irreducibility of $f$.

In each row a coefficient of $f$ is nonintegral, so none of its roots is a root of unity. The divisor theorem for K3 surfaces \cite[Theorem~1.5]{iik} gives precisely the Picard ranks in Proposition~\ref{models}. In the normalized polynomial before any division all coefficient valuations are at least $-1$ and the first valuation $-1$ occurs at index $h$ as listed. Reflection gives the lower Newton polygon with slopes $-1/h,0,1/h$, the two nonzero slopes having multiplicity $h$ each. Here the nonzero normalized slopes exclude the supersingular case. Proposition~2.4 of \cite{iiks} gives the polygon in finite height. For the identification of its parameter $h$ with the height of the formal Brauer group see Remark~2.3 through Remark~2.6 and the paragraph following Remark~2.6 there.

For each of the first four rows the section and fibre generate the whole geometric Picard lattice by unimodularity. In this hyperbolic plane there is only one nef primitive isotropic ray and one effective irreducible class of square $-2$. Hence every automorphism preserves the pencil and fixes the section as a curve. In \eqref{three} the unique zero of $j$ is infinity, so the action on the base has form $t\mapsto a t+b$. The leading two coefficients of $B_h$ force $a^{12}=a^{11}=1$, since twelve vanishes in characteristic three. Then the degree-ten term forces $b=0$. On $D$ the four zeros of $j$ are $\PP^1(\F_3)$, so the base action is in $\operatorname{PGL}_2(\F_3)$ by uniqueness on triples. The homogeneous $C$ changes by the determinant and its sixth power is fixed. Thus the action must preserve the homogeneous $N$. Substitution of the twenty-four matrices, normalized by their first nonzero entry, leaves just the identity, as verified in the script. On every generic fibre in these rows nonconstant $j$ leaves just the identity and inversion fixing the origin. This finishes Proposition~\ref{models}.

\subsection{The orientations}

For $X_2,X_3,X_5$ take $\delta^2=-11$ and for $D$ take $\delta^2=-3$. In each case $K=\Q(\delta)$. The following coefficient rows in \emph{ascending} order, grouped as a real and a $\delta$ row, specify $6g$. The identities below can be checked by multiplication from \eqref{countsdata}.
\[
\setlength{\arraycolsep}{4pt}
\begin{array}{cc|rrrrrrrrrrr}
 &&0&1&2&3&4&5&6&7&8&9&10\\
 \midrule
 X_2&1&-5&-8&4&2&-12&-4&10&2&-7&3&6\\
 &\delta&1&-2&-2&2&0&-4&-2&2&-1&-3&0\\
 X_3&1&-5&5&0&-6&5&1&-6&5&0&-6&6\\
 &\delta&1&-1&0&0&-1&1&0&-1&0&0&0\\
 X_5&1&-5&-8&2&10&13&4&-9&-12&-9&3&6\\
 &\delta&1&-2&-4&-2&1&4&3&0&-3&-3&0\\
 D&1&3&-3&0&3&-3&3&-3&3&0&-6&6\\
 &\delta&-3&3&0&-1&1&-1&1&-1&0&0&0
\end{array}
\]
One has
\begin{equation}\label{orient}
                  f=g\bar g,\qquad
                  x^{10}g(1/x)=g(0)\bar g(x).
\end{equation}
Orient the ten inverse pairs by the roots of $g$. Their product is $\beta$ of \eqref{beta} on each $X_h$ and $(1-\sqrt{-3})/2$ on $D$. The latter is a primitive sixth root. The former has trace $-5/3$ and is nontorsion.

The splitting field $M$ of $\Phi$ in each row of \eqref{primes} is totally real with group $S_{10}$. Indeed the first two patterns give transitivity and a transitive point stabilizer, while the seventh power from the third gives a transposition. Conjugating it gives every transposition. The splitting field of $f$ is $M K$. For each root $z$ of $\Phi$ take the linear gcd of $g$ and $x^2-zx+1$ using \eqref{orient}. Conversely the coefficients of the chosen factor recover $K$ in the splitting field. Thus the group acts by all permutations and simultaneous inversion, with group $S_{10}\times C_2$. In particular the field of a single oriented root has $K$ as its only quadratic subfield, since its stabilizer is $S_9\times1$.

\section{The integral relation lattice}\label{lattice}

We first specify the two remaining orientations, on $T$. Write
\[
        H(z)=3z^4+6z^3+14z^2+11z+9,\qquad
        R(x)=1-x^2-x^3,\qquad L(x)=x^2+x .
\]
There is a polynomial identity
\begin{equation}\label{quartic}
                        3f(x)=L(x)^4 H(R(x)/L(x)).
\end{equation}
The factor degrees of $H$ modulo $2$ and $17$ are respectively $4$ and $1,1,2$, with squarefree reductions. For a root $\alpha$ of $f$ the degree-twelve field $L_0=\Q(\alpha)$ therefore contains the quartic $K_0$ generated by $z=R(\alpha)/L(\alpha)$. The latter is non-Galois, since its permutation action has a nonidentity element fixing a root. The cubic over $K_0$ is
\[
                      x^3+(z+1)x^2+zx-1 .
\]
Consequently the four embeddings of $K_0$ give four triples of product one.

The field $L_0$ is CM. Its real subfield generated by $\alpha+\alpha^{-1}$ is totally real of degree six, and $L_0$ is totally imaginary quadratic over it. Complex conjugation is central on the normal closure and preserves every subfield. Since four does not divide six, $K_0$ is itself CM, with real quadratic subfield. An imaginary quadratic subfield of $L_0$ would be contained in $K_0$ by the odd degree $[L_0:K_0]=3$, making $K_0$ biquadratic. This is impossible. In particular the triple relations here do not arise from an imaginary quadratic subfield. Complex conjugation pairs the four triples, giving two oriented triples $U_1,U_2$ by choosing one from each pair.

Write $\idn_h$ for the vector of ones on the ten letters of $X_h$, and use $\idn_D,\idn_{U_1},\idn_{U_2}$ similarly. These vectors have disjoint supports in the coordinate lattice of all five surfaces.

\begin{theorem}\label{relations}
The five lists have no repeated labels modulo torsion, including up to inversion among the chosen representatives. Their full integral relation lattice is
\[
 \Gamma=
 \left\{\sum_{h=2,3,5} n_h\idn_h:\sum_h n_h=0\right\}
 \ \oplus\ \Z\idn_D\ \oplus\ \Z\idn_{U_1}\ \oplus\ \Z\idn_{U_2}.
\]
Before taking powers of Frobenius the associated product is exactly one except for the factor $((1-\sqrt{-3})/2)^{n_D}$, where $n_D$ is the coefficient of $\idn_D$.
\end{theorem}

\begin{proof}
Use the rational signed permutation modules on the representatives. Inversion of a letter acts by negation. Map them equivariantly to
\[
              (\overline{\Q}^{\,*}/\mu_\infty)\otimes_\Z\Q
\]
by the letters, using the finite Galois group of the joint splitting field on the span of their images. Each of the first four modules splits into the indicator line and the signed augmentation space of dimension nine. The latter is irreducible, since a nonconstant vector and a transposition give a nonzero multiple of a coordinate difference. It is faithful on its own $S_{10}\times C_2$, since no permutation negates every coordinate difference.

None of the four augmentation spaces maps to zero. For $D$ this would make all ten labels equal modulo torsion with torsion product, contradicting the nonintegral polynomial. For $X_h$ their common class would force the same nonzero valuation on all ten at some place over three by \eqref{beta}. There are zero slopes in the normalized polygon, necessarily present in both orientations, which excludes this.

The four augmentation representations remain pairwise inequivalent on the joint Galois group. Equal kernels would force equality of the splitting fields, hence of their maximal real subfields. Each of the latter has only one quadratic subfield, given by its discriminant, and the four squareclasses in \eqref{primes} are distinct, as checked by testing pairwise products for squares. The augmentation images thus form a direct sum. On the indicator lines only the three equal copies of the class of $\beta$ remain.

For $T$ each triple is transported with a uniform sign. The pattern $1,2,3$ at $29$ fixes a pair, so it preserves the two triples of pairs separately. Squaring the permutation on all labels removes the signs and gives a three-cycle on just one triple. By conjugation we have such a three-cycle on the other. If a relation on these six coordinates is nonconstant on a triple, subtract its cyclic translate. The cyclic span is the whole rational two-dimensional augmentation space there, by irreducibility of $x^2+x+1$. This makes the three labels equal modulo torsion, impossible since their product is one and none is torsion. Thus the kernel consists exactly of the two indicator lines. The image of this module has dimension four and has no one-dimensional subrepresentation. Indeed any such line would be fixed by both three-cycles, whose common fixed space after removing both indicators is zero.

Semisimplicity for the finite joint group now excludes any further dependence between these images. Intersecting the rational kernel with the integer lattice gives exactly the displayed lattice, since the supports of the indicators are disjoint. There is no nonzero vector of length one or two, proving separation. The product formula follows from \eqref{orient} and \eqref{quartic}.
\end{proof}

\subsection{First occurrences}

\begin{proof}[Proof of Theorem~\ref{main}]
Use Proposition~\ref{models} and restrict Theorem~\ref{relations} to the indicated rows. Each label has multiplicity one. After splitting coefficients the geometric Tate space is the sum of ordered words of torsion product. A word with balanced counts for every inverse pair is made from pairings, which are algebraic by the square theorem. A word on one of $X_2,X_3,X_5$ is always balanced if it is geometric Tate. On two distinct rows every unbalanced geometric Tate word has signed counts a nonzero multiple of $\idn_h-\idn_j$. It therefore requires at least ten slots in each row. In bidegree $(10,10)$ one may take any permutation of the ten chosen labels in the first row and of the ten inverse labels in the second, or reverse the orientations. These are distinct lines and their products are exactly one by \eqref{beta}. The two orbits under separate permutations give two independent symmetric tensors. Extra K\"unneth pieces using divisors or outer degrees have fewer transcendental slots and give no excess. Tensor products, permutations and contractions of balanced tensors stay balanced. Theorem~\ref{mixed} supplies algebraicity in every degree with the specified higher abelian input.
\end{proof}

For $D$ the first geometric excess has dimension $2\cdot10!=7\,257\,600$ on the tenth power, fixed over $\F_{3^6}$. For $T$ it has dimension $4\cdot3!=24$ on the cube, fixed already over $\F_3$. The orbit calculation gives these counts directly. The new pencil and \eqref{compare} supply the auxiliary cycles. The equality $\Lambda=\Gamma$ remains open in general.

\paragraph{Research disclosure.}
The contributor directed the research and selected the results for submission. OpenAI Codex (GPT-6) generated most of the text and developed the arguments and computations. Separate AI agents reviewed the proof and proposed corrections. No human checking or understanding of any part is claimed. The programs check only finite identities and arithmetic.

\end{document}